\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\leg}[1]{\left(\frac{#1}{p}\right)}
\newcommand{\Res}{\operatorname{rem}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\eps}{\varepsilon}
\newcommand{\calO}{\mathcal O}
\newcommand{\ang}[1]{\langle #1\rangle}

\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}

\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\title[Reflection of central binomial cubes]{Reflection at odd cutoffs and the twelve normalizations of central binomial cubes in Sun's Conjecture 22}
\date{December 29, 2026}
\hypersetup{pdftitle={Reflection at odd cutoffs and the twelve normalizations of central binomial cubes in Sun's Conjecture 22},pdfauthor={Vedran Mendusic and Santiago Pineda Montoya}}
\begin{document}
\begin{abstract}
Reflection about the index $(p^r-1)/2$ converts a normalized full sum of central binomial cubes into an odd truncation at the reciprocal base. This works in both directions, to arbitrary fixed precision, including at multipliers with carries. We give a proof of the twelve congruences in Z.-W. Sun's Conjecture 22 with the factor $(-64)^{(n-1)/2}$ in (2.20). The exponent $n-1$ fails already at $p=7$, $n=3$. Three rational correspondences determine the required rows of a cubic digit matrix at the negative bases. For the positive bases we adapt the double-zero method of AE Studio and retain the factors of the multiplier before taking residues. The argument for the last congruence retains the second digit.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
The sums in Conjecture 22 of Z.-W. Sun \cite[pp.~18--20]{sun}
come in six pairs, one with an unrestricted positive multiplier and one with an odd multiplier.
The useful pairing interchanges bases. For example, the residue of a half sum at $-512$ determines the residue of a full sum at $-8$ once independence of the multiplier has been proved.
The divisors in this question can have arbitrarily high valuation, even for multipliers prime to $p$.

Fix a prime $p\ge5$. Put $C_j=\binom{2j}j$, $v=v_p$ with $v(p)=1$,
$\eps=\leg{-1}$ and $\nu=\leg{2}$, using the Legendre symbol.
Define the Euler and Bernoulli numbers and the Euler polynomials by
\[
 \frac1{\cosh z}=\sum_{j\ge0} E_j\frac{z^j}{j!},\quad
 \frac{z}{e^z-1}=\sum_{j\ge0}B_j\frac{z^j}{j!},\quad
 \frac{2e^{xz}}{e^z+1}=\sum_{j\ge0}E_j(x)\frac{z^j}{j!}.
\]
Write $E=E_{p-3}$, $P=E_{p-3}(1/4)$, $B=B_{p-3}$ and $H=\sum_{i=1}^{p-1}1/i$.
The power series identities truncated after degree $p-3$ show that $E,P,B$ are integral at $p$.
We will also see that $H\in p^2\Zp$.

For a row $i=(M,A,b,\chi)$ with $M\in\Zp^\times$, $A,b\in\Zp$ and $\chi=\pm1$ set
\[
 v_i(k)=C_k^3M^{-k},\quad S_i(n)=\sum_{k=0}^{n-1}(A+bk)v_i(k),\quad
 T_i(t)=S_i((t+1)/2)\quad(t\text{ odd}).
\]
For positive integers $a,n,t$, with $t=2j+1$, put
\begin{equation}\label{eq:quot}
 \cF_i^{(a)}(n)=\frac{S_i(pn)-p\chi S_i(n)}{(pn)^a v_i(n)},\qquad
 \cH_i^{(a)}(t)=\frac{T_i(pt)-p\chi T_i(t)}{(pt)^a v_i(j)} .
\end{equation}
Division takes place in $\Qp$ before reduction. Subscripts consisting of a base refer to the following rows.
\[
\begin{array}{c|rrrrrrr}
 M&-8&16&-64&256&-512&4096&1\\ \hline
 A&1&1&1&1&1&5&8\\
 b&3&3&4&6&6&42&21\\
 \chi&\eps&1&\eps&\eps&\eps\nu&\eps&1
\end{array}
\]

\subsection{Main results}
The last row is useful for relating the problem to Conjecture 21.
The reflection theorem applies without the special restrictions of this table.

\begin{introtheorem}[Reflection]\label{th:reflection}
Let $i=(M,A,b,\chi)$ be as above. Suppose $c\in\Zp^\times$ and
\[
 i'=(4096/M,(b-2A)/c,2b/c,\eta\chi),\qquad
 \eta=\eps\leg{M}.
\]
For all $a,d\ge1$ and $u\in\Zp$ the following assertions are equivalent:
\[
\begin{aligned}
 &\cF_i^{(a)}(n)\in u+p^d\Zp &&\text{for every }n\ge1,\\
 &\cH_{i'}^{(a)}(t)\in\frac{(-1)^a\eta}{2^{a-1}c}u+p^d\Zp
 &&\text{for every positive odd }t .
\end{aligned}
\]
\end{introtheorem}
The proof in Section~\ref{sec:reflection} uses moving indices approaching a fixed $p$-adic number. It requires no analytic interpolation of the quotients.

\begin{introtheorem}[Full and odd cutoffs]\label{th:main}
For the rows above, and every $n\ge1$ and odd $t\ge1$, the two entries on each line are the residues of \eqref{eq:quot}. All residues are modulo $p$ except (2.23), which is modulo $p^2$ and requires $p\ge7$.
\[
\begin{array}{ccrr|ccrr}
\text{Sun}&M&a&\cF_M^{(a)}(n)&\text{Sun}&M&a&\cH_M^{(a)}(t)\\ \hline
(2.12)&-8&3&-E &(2.18)&-8&3&\nu P/4\\
(2.13)&16&4&7B/3 &(2.19)&16&3&2\eps E\\
(2.14)&-64&3&-8E &(2.20)^*&-64&3&E\\
(2.15)&256&3&-32E &(2.21)&256&4&7\eps B/24\\
(2.16)&-512&3&-4P &(2.22)&-512&3&\nu E/4\\
(2.17)&4096&3&-512E &(2.23)&4096&4&-3\eps H/(4p^2)
\end{array}
\]
Here $(2.20)^*$ uses $(-64)^{(t-1)/2}$ as numerator factor. With $(-64)^{t-1}$ instead, the congruence holds precisely when
\[
 E\equiv0\pmod p\quad\text{or}\quad (-64)^{(t-1)/2}\equiv1\pmod p.
\]
\end{introtheorem}
For (2.14), (2.15), (2.17) the quotients as written by Sun are $8/M$ times ours, since $\binom{2n-1}{n-1}=C_n/2$. In (2.19), (2.21) and (2.23), respectively, $4^{t-1}$, $16^{t-1}$ and $64^{t-1}$ are exactly $M^{(t-1)/2}$. The star records the exponent issue in the accessible text of \cite[(2.20)]{sun}. Section~\ref{sec:assembly} finishes the proof and supplies a counterexample independent of the transfer arguments.

\subsection{Earlier results}
Sun \cite[Theorem 1.1]{sun64} treated $-64$ at multiplier one. Mao
\cite[Theorems 1.1 and 1.5]{mao} obtained both residues at $-512$ at that multiplier. At $256$ we use the full sum of Mao and Wen \cite[Theorem 1.1]{mw} and the half sum of Mao and Sun \cite[Theorem 1.1]{ms}. Sun's Remark 22(c) also credits Chen, Xie and He, Hu and Mao, Mao and Zhang, and Hu for earlier evaluations of (2.12), (2.17), (2.19) and (2.23), respectively, at multiplier one.

Pineda Montoya \cite[Theorem F and Sections 9--11]{sp} treated the two cutoffs at base one, and the transfer at $-8$ there anticipates part of the full-sum argument. The digit calculation below is related to the transfer for other factorial sums in \cite[Sections 3--7]{pm}. We credit Z.-H. Sun \cite{zh} for the change-of-frame and common-lift approach. Here the rational functions can be checked by differentiation on the parameter line. No identification with a geometric Frobenius is required.

AE Studio \cite[Theorem 1.1]{ae} gave the four all-multiplier claims (2.15), (2.17), (2.21) and (2.23). Its discussion also noted the relevance of \cite{sp} to (2.12) and (2.17). We include the necessary double-zero argument, with a common leading-coefficient comparison for the shifted and shortened cutoffs. We credit these four conclusions and the underlying method to that preprint. The argument here uses no theorem from it as a black box. We make no assertion of priority for the prime-length evaluations or the four all-multiplier results.

\section{Proof strategy and dependencies}
The negative bases require a single row of a matrix of rank three. Two fixed-point calculations and a change of parameter determine this row. At the positive bases, interpolation of a binomial convolution handles the stronger fourth powers. The two methods use the same elementary factorial ratio.
\begin{center}
\begin{tikzpicture}[>=Stealth, every node/.style={font=\footnotesize,align=center},
compbox/.style={draw,rounded corners=2pt,inner sep=4pt,text width=37mm},
main/.style={compbox,thick,fill=black!6},ext/.style={compbox,dashed,draw=citeblue}]
\node[compbox] (a) at (0,0){Unit factorials\\Lemma~\ref{lem:unit}};
\node[compbox] (b) at (-4.8,-1.7){Complementary tails\\Lemma~\ref{lem:tail}};
\node[compbox] (c) at (0,-1.7){Digit remainder\\Lemma~\ref{lem:digit}};
\node[compbox] (d) at (4.8,-1.7){Double zeros\\Lemma~\ref{lem:poly}};
\node[main] (e) at (-4.8,-3.4){Reflection\\Theorem~\ref{th:reflection}};
\node[compbox] (f) at (0,-3.4){Horizontal matrix\\Lemma~\ref{lem:matrix}};
\node[compbox] (g) at (4.8,-3.4){Cutoff coefficients\\Lemma~\ref{lem:coef}};
\node[ext] (i) at (-4.8,-5.2){Prime values\\\cite{sun64,mao,mw,ms}};
\node[compbox] (j) at (0,-5.2){Negative bases\\Proposition~\ref{prop:neg}};
\node[compbox] (k) at (4.8,-5.2){Positive bases\\Proposition~\ref{prop:pos}};
\node[main] (m) at (0,-7.1){Pairing and residues\\Theorem~\ref{th:main}};
\foreach \x/\y in {a/b,a/c,a/d,b/e,c/f,d/g,f/j,g/k,i/m,j/m,k/m}
 \draw[->] (\x)--(\y);
\draw[->] (e.west)--++(-.38,0)|-(m.west);
\end{tikzpicture}
\end{center}
Thin boxes indicate internal steps, shaded boxes the main conclusions and the dashed box the external prime values. In particular, the positive-base argument first proves constancy and only then uses the prime values. The fourth-order calculation at $4096$ evaluates its own constant.

\section{Unit products and their interpolation}\label{sec:unit}
Write $\Zp\ang{X}$ for power series with integral coefficients tending to zero $p$-adically. Congruence of such series means coefficientwise congruence. Set
\[
 P_m=\sum_{i=1}^{p-1}i^{-m},\qquad
 H_m^*(N)=\sum_{\substack{1\le i\le N\\p\nmid i}}i^{-m},\qquad
 e=\begin{cases}4&p=5,\\5&p\ge7.\end{cases}
\]
We use a unit product in the form of \cite[Section 4]{ae}.
\begin{lemma}\label{lem:unit}
There is an odd series $U\in p^3\Zp\ang{X}$ satisfying $U(0)=0$ and
\[
 U(X+1)-U(X)=\log W(X),\qquad W(X)=\prod_{i=1}^{p-1}(1+pX/i).
\]
Put $R(X)=\exp(U(2X)-2U(X))$, $\gamma=6[X^3]U$. Then
\begin{align}
 R(X)&\in 1+\gamma X^3+p^e X^5\Zp\ang{X},&
 \gamma&\equiv-p^2P_2\pmod{p^e},\label{eq:R}\\
 U'(X)-U'(0)&\in\tfrac12\gamma X^2+p^eX^4\Zp\ang{X},&
 U''(X)&\in\gamma X+p^eX^3\Zp\ang{X}.\label{eq:U}
\end{align}
For all integers $k\ge0$,
\[
 R(k)=C_{pk}/C_k,\quad U'(k)-U'(0)=pH_1^*(pk),\quad U''(k)=-p^2H_2^*(pk).
\]
For $t=2j+1>0$, $b_j^*=C_j/16^j$, one has
\begin{equation}\label{eq:half}
 b_{(pt-1)/2}^*/b_j^*=\eps/R(t/2).
\end{equation}
\end{lemma}
\begin{proof}
The sum of powers on $\mathbb F_p^\times$ gives $P_m\equiv0\bmod p$ unless $p-1\mid m$. Pairing $i$ with $p-i$ gives $2H\equiv-pP_2\bmod p^2$, so $H\in p^2\Zp$.
For $m\ge1$ let $s_m$ be the polynomial giving $\sum_{i=0}^{k-1}i^m$ at $k$. Expansion of $i^m$ into falling factorials $(i)_a=i(i-1)\cdots(i-a+1)$ has integral coefficients by $i(i)_a=(i)_{a+1}+a(i)_a$. Since summing $(i)_a$ gives $(k)_{a+1}/(a+1)$, the coefficients of
\[
 U(X)=\sum_{m\ge1}\frac{(-1)^{m-1}p^mP_m}{m}s_m(X)
\]
in the $m$th summand have valuation at least
$m-v(m)-\lfloor\log_p(m+1)\rfloor+v(P_m)$.
The first three bounds are at least $3,3,4$.
For $4\le m\le8$ they are at least $5$ when $p\ge7$ (at $p=7,m=6$ the bound is $5$), and at least $3,4,5,6,7$ respectively when $p=5$.
For $m\ge9$, $m-2\log_5(m+1)>5$ and increases to infinity.
This proves convergence and the difference equation. Since $W(-1-X)=W(X)$ by reversing the factors, $-U(-X)$ has the same difference and initial value. Equality at the nonnegative integers gives equality of restricted series: a nonzero first Taylor term dominates all later ones along sufficiently small nonzero $p$-powers.

Only odd powers survive. In degree at least five all coefficients of $U$ belong to $p^e\Zp$, with the possible exception of degree five at $p=5$. Differentiation multiplies this coefficient by five, and $U(2X)-2U(X)$ multiplies it by $30$. The exponential terms of order $m\ge2$ have valuation at least $3m-v(m!)\ge6$ and degree at least six. This proves the series estimates. Differentiating the difference equation once and twice and summing from $0$ to $k-1$ gives the derivative identities, since $U''(0)=0$. Taking $k=1$ gives the congruence for $\gamma$.

Let $\Pi(K)$ be the product of the integers from $1$ to $K$ prime to $p$, and $\Pi_o(K)$ its odd subproduct. Then $V=\exp U$ satisfies
$V(k)=\Pi(pk)/((p-1)!)^k$. Removing the multiples of $p$ from $(2pk)!/(pk)!^2$ gives $R(k)$.
For $K=pt$, $V(-X)V(X)=1$ yields
\[
 V(t/2)^2=W(-1/2)\prod_{\ell=1}^j W(\ell-1/2)^2
 =\eps\frac{\Pi_o(K)^2}{(2^{p-1}(p-1)!)^t}.
\]
Indeed, the first factor has numerators $\pm1,\pm3,\ldots,\pm(p-2)$ after clearing twos. Subsequent numerators run through the odd units between consecutive odd multiples of $p$.
Thus $R(t/2)=\eps 2^{(p-1)t}\Pi(K)/\Pi_o(K)^2$.
Putting $J=(K-1)/2$ gives $\Pi(K)=2^{(p-1)t/2}\Pi(J)\Pi_o(K)$ by extracting the even terms. Consequently
\[
 b_J^*/b_j^*=4^{-(p-1)t}\Pi(K)/\Pi(J)^2
 =2^{-(p-1)t}\Pi_o(K)^2/\Pi(K),
\]
as required.
\end{proof}

\section{Reflection about a moving endpoint}\label{sec:reflection}
This step explains why a half sum can determine a complete sum. Put $N_r=(p^r-1)/2$ and $w_r=v_i(N_r)$ for the row in Theorem~\ref{th:reflection}.
\begin{lemma}\label{lem:tail}
Each $w_r$ is a unit. For every fixed $l\ge0$ one has
\[
 \lim_{r\to\infty}\frac{w_{r+1}}{w_r}=\eta,\qquad
 \lim_{r\to\infty}\frac{v_i(N_r-l)}{w_r}=v_{i'}(l).
\]
The corresponding weight tends to $-c(A'+b'l)/2$, where $i'=(M',A',b',\chi')$.
\end{lemma}
\begin{proof}
By \eqref{eq:half} at $t=p^r$ and $R(0)=1$,
\[
 \frac{C_{N_{r+1}}}{C_{N_r}}
 =\frac{\eps\,16^{(p-1)p^r/2}}{R(p^r/2)}
 \longrightarrow\eps .
\]
All these ratios are units, and $C_{N_0}=1$. For any $p$-adic unit $x$, $x^{(p-1)p^r/2}$ tends to $\leg{x}$, since $x^{(p-1)/2}$ is that sign times a principal unit and repeated $p$th powers of a principal unit tend to one. This proves the first limit including $M^{-N_r}$.
Next $C_{m-1}/C_m=m/(2(2m-1))$. Setting $m=N_r-s$ for $0\le s<l$ and using continuity of each rational factor at $-1/2-s$ gives
\[
 \lim_r C_{N_r-l}/C_{N_r}
 =\prod_{s=0}^{l-1}\frac{2s+1}{8(s+1)}=C_l/16^l .
\]
Taking cubes and multiplying by $M^l$ proves the second limit. The weight tends to $A-b/2-bl$, as asserted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:reflection}]
Assume the full-sum assertion and define the difference at the two central endpoints
\[
 D_r=S_i(N_{r+1}+1)-p\chi S_i(N_r+1).
\]
We first show $D_r\to0$. The index $n=N_r+1$ has $v(C_n)=r$ by the ratio formula above. Thus $S_i(pn)-p\chi S_i(n)$ tends to zero by the assumed integrality. Here $pn=N_{r+1}+1+(p-1)/2$. For $1\le k\le(p-1)/2$ the ratio
\[
 \frac{C_{N_{r+1}+k}}{C_{N_{r+1}}}
 =\prod_{s=1}^k\frac{2(2N_{r+1}+2s-1)}{N_{r+1}+s}
\]
has valuation $r+1$ since the first numerator contains $p^{r+1}$ and every denominator is a unit. The omitted terms tend to zero as well.

Fix $t=2j+1$ and let $J=(pt-1)/2$. For large $r$ use $n_r=N_r-j>0$, so $pn_r=N_{r+1}-J$. Subtracting the last $J+1$ and $j+1$ terms from $D_r$ and dividing by $w_r$ gives, by Lemma~\ref{lem:tail},
\[
 \lim_r\frac{S_i(pn_r)-p\chi S_i(n_r)}{w_r}
 =\frac{c\eta}{2}\big(T_{i'}(pt)-p\eta\chi T_{i'}(t)\big).
\]
Meanwhile $(pn_r)^av_i(n_r)/w_r$ tends to $(-pt/2)^av_{i'}(j)$, nonzero in $\Qp$ even in the presence of carries. The quotient therefore tends to $(-1)^a2^{a-1}c\eta\,\cH_{i'}^{(a)}(t)$. The coset $u+p^d\Zp$ is closed, proving the implication.

Conversely, the half-sum assertion for the row $i'$ at $t=p^r$ makes its central difference tend to zero because of the factor $(p^{r+1})^a$. Take $t_r=p^r-2n$ with $n\ge1$ fixed. The short and long endpoints are now $N_r-n$ and $N_{r+1}-pn$, so the removed tails have respectively $n$ and $pn$ terms. Applying the lemma to $i'$ returns $i$ with constant $4/c$, since
\[
 b'-2A'=4A/c,\quad 2b'=4b/c,\quad
 \eps\leg{4096/M}=\eta .
\]
The numerator divided by $v_{i'}(N_r)$ tends to $(2\eta/c)(S_i(pn)-p\chi S_i(n))$. The denominator divided by the same unit tends to $(-2pn)^av_i(n)$. Hence the limiting half quotient is $(-1)^a\eta\,\cF_i^{(a)}(n)/(2^{a-1}c)$. This proves the reverse implication and Theorem~\ref{th:reflection}.
\end{proof}

\section{The cubic digit and its remainder}\label{sec:digit}
We next show that for each negative base the full quotient at exponent three is integral and constant modulo $p$. The correspondence argument will only involve rational functions of a single variable. We supply the analytic details of the finite-sum step first.

Let $\calO$ denote the integers of a finite unramified extension of $\Qp$. Our coefficient ring $D$ is either $\calO$ or the $p$-adic completion of a localization of $\calO[r]$ obtained by inverting polynomials that are units at the points under consideration and at zero. If a polynomial in that localization has zero expansion at zero modulo $p^s$, clearing its denominator proves that it vanishes modulo $p^s$. Thus the completion embeds by expansion into $\calO[[r]]$. In the variable case write $\partial=r\,d/dr$, which extends continuously to $D$.

Take $f,g\in D$ with $f^p/g=\lambda\in1+pD$ after cancelling powers of $r$, and $1-64g$ a unit. Let $X$ be an independent variable. Set
\[
 L(X)=(X+1/2)^3,\quad
 K_g Q=X^3 Q(X)-64g L(X)Q(X+1),\qquad
 A_d(Y)=\prod_{j=0}^{d-1}\frac{64L(Y+j)}{(Y+j+1)^3}.
\]
For $m=0,1,2,3$ define
\[
 Z_m(X)=R(X)^3\lambda^X\sum_{d=0}^{p-1}(pX+d)^m A_d(pX)f^d ,
\]
where $\lambda^X=\exp(X\log\lambda)$. The convention for exponent zero is $1$. These are restricted series over $D$ by the unit denominators. At $X=k\ge0$,
\begin{equation}\label{eq:block}
 C_k^3g^k Z_m(k)=\sum_{d=0}^{p-1}(pk+d)^m C_{pk+d}^3 f^{pk+d}.
\end{equation}
Indeed Lemma~\ref{lem:unit} gives the starting index $pk$, and each further ratio is the corresponding factor of $A_d$.

The leading term of $K_g X^j$ is $(1-64g)X^{j+3}$. Successive leading-term cancellation on polynomials yields unique division into $K_g Q$ plus a remainder $\Res_g$ of degree at most two. Each operation preserves integrality. Reducing restricted series modulo $p^s$ gives polynomials, and the unique quotients and remainders at these precisions are compatible under reduction. This defines the same division for restricted series. Identify a remainder with its coefficient row in ascending order and let $F(f,g)$ have rows $\Res_g Z_0,\Res_g Z_1,\Res_g Z_2$.

\begin{lemma}[Exact finite endpoint]\label{lem:digit}
Suppose $f=g=1/M$ with $M$ a rational $p$-adic unit and $1-64/M$ a unit. If $(A,b,0)F(f,f)=p\chi(A,b,0)$ for an integral weight, then there is a series $u\in\Zp\ang{X}$ constant modulo $p$ such that
\[
 \cF_i^{(3)}(n)=u(n)\qquad(n\ge1).
\]
\end{lemma}
\begin{proof}
The hypothesis writes $AZ_0+bZ_1-p\chi(A+bX)=K_f Q$. Modulo $p^3$ the left side has degree at most two. Indeed $R^3\equiv1$, the finite factor has coefficients in $p^j\Zp$ in degree $j$, and $\lambda^X$ has coefficients of valuation at least $j-v(j!)$, at least three for $j\ge3$. Division gives $Q\in p^3\Zp\ang{X}$. Modulo $p^4$ the left side has degree at most three by \eqref{eq:R} and $j-v(j!)\ge4$ for $j\ge4$. Consequently $Q/p^3$ is constant modulo $p$.
Multiplication by $C_k^3f^k$ converts $K_fQ(k)$ into
\[
 k^3 C_k^3 f^k Q(k)-(k+1)^3 C_{k+1}^3 f^{k+1}Q(k+1).
\]
Summing \eqref{eq:block} over $0\le k<n$ leaves just the negative endpoint. Thus $u=-Q/p^3$.
\end{proof}

\subsection{Differentiating the remainder}
For $x$ put $z=64x$, $a_z=z/(2(1-z))$, $b_z=z/(16(1-z))$ and write
\[
 A_z=\begin{pmatrix}0&1&0\\0&0&1\\2b_z&3a_z/2&3a_z\end{pmatrix}.
\]
For rational functions $f,g$ as above set $\ell_f=\partial f/f$, $\ell_g=\partial g/g$ whenever these logarithmic derivatives lie in $D$. Put $z=64f$ and $z'=64g$.
We claim
\begin{equation}\label{eq:horiz}
 \partial F=\ell_f A_zF-\ell_g FA_{z'} .
\end{equation}
For a polynomial $P$ of degree at most two, $\Res_g(XP)$ is its row times $A_{z'}$, by $X^3\equiv64g L(X)$ in this reduction. For general $P$,
\[
 \partial\Res_g P=\Res_g\big((\partial+\ell_g X)P\big)-\ell_g(\Res_g P)A_{z'}.
\]
Indeed $(\partial+\ell_g X)K_g Q=K_g((\partial+\ell_g X)Q)$ by the shift. Differentiating $Z_m$ now gives $(\partial+\ell_g X)Z_m=\ell_f Z_{m+1}$ since $\partial\log\lambda=p\ell_f-\ell_g$. In the last row we use
\[
 Z_3-z(Z_3+\tfrac32 Z_2+\tfrac34 Z_1+\tfrac18 Z_0)
 =p^3K_g(R^3\lambda^X).
\]
At $X=k$ this is the telescoping of consecutive indices in \eqref{eq:block}, from $pk$ to $p(k+1)$. We cancel $C_k^3g^k$ in the characteristic-zero domain of expansions before evaluating at zero. In these applications $g$ is nonzero as a series. Equality for nonnegative integers implies equality of series by embedding in $\calO[[r]]$ and applying the identity principle coefficient by coefficient in $r$. This proves \eqref{eq:horiz}. If $f(0)=g(0)=0$ and $\lambda(0)=1$, only $d=0$ remains at zero, where reduction is modulo $X^3$. By \eqref{eq:R},
\[
 F(0)=\Pi:=\diag(1,p,p^2).
\]

\section{Rational correspondences at the negative bases}\label{sec:corr}
Write
\[
 E_z=\begin{pmatrix}1&0&0\\0&1/2&0\\-b_z&-a_z/2&1/2\end{pmatrix},
 \qquad B_z=\begin{pmatrix}-a_z&2&0\\ b_z&0&1\\0&2b_z&a_z\end{pmatrix}.
\]
Direct multiplication, using $z\,da_z/dz=a_z/(1-z)$, $b_z=a_z/8$, gives
\[
 (z\,dE_z/dz+E_z A_z)E_z^{-1}=B_z+a_z I.
\]
For $z'=64g$ define
\[
 \delta=(1-z)^{(p-1)/2}\left(\frac{1-z'}{(1-z)^p}\right)^{1/2},\qquad
 U_f=\delta^{-1}E_zF(f,g)E_{z'}^{-1}.
\]
The square root in parentheses is the one congruent to $1$ modulo $p$, since $z'\equiv z^p$. We have $\delta^2=(1-z')/(1-z)$, so
$\partial\log\delta=\ell_f a_z-\ell_g a_{z'}$. Equation \eqref{eq:horiz} becomes
\begin{equation}\label{eq:B}
 \partial U_f=\ell_f B_zU_f-\ell_g U_fB_{z'},\qquad U_f(0)=\Pi
\end{equation}
when the stated cusp conditions hold.

\begin{lemma}[A rational change of argument]\label{lem:matrix}
Let $z_1,z_2$ be rational functions with coefficients in $\Zp$, vanishing at $0$, and let $\rho$ be an integral unit in an unramified extension with Frobenius $\sigma$. Suppose $z_i(\rho)$ is rational and both $z_i(\rho)$ and $1-z_i(\rho)$ are units. The functions $z_i$ are regular at $0,\rho$ modulo $p$ and have the form $64d_i r^{m_i}(1+O(r))$ at zero, with $d_i$ units, $m_1=1$, $m_2\ge1$ prime to $p$ and $d_2^{p-1}=(d_1^{p-1})^{m_2}$.
Write $\ell_i=\partial\log z_i$, units at $0,\rho$, and put
\[
 K=\ell_1/\ell_2,\qquad h=\frac{\ell_2a_{z_2}-\ell_1a_{z_1}-\partial\log K}{2\ell_2}.
\]
Assume
\begin{equation}\label{eq:ricc}
 \partial h=\ell_2(b_{z_2}+a_{z_2}h-h^2)-\ell_1 Kb_{z_1}.
\end{equation}
With $w_i=z_i(\rho)$ set
\[
 L_i=\leg{1-w_i}E_{w_i}F(w_i/64,w_i/64)E_{w_i}^{-1},\qquad
 D=\left.\frac1K
 \begin{pmatrix}1&0&0\\ h&K&0\\h^2&2hK&K^2\end{pmatrix}\right|_{r=\rho}.
\]
For $q(v)=v_0v_2-v_1^2$ one has
\[
 D L_1=L_2\sigma(D),\qquad \det L_i=p^3,\qquad q(L_i v)=p^2q(v).
\]
\end{lemma}
\begin{proof}
Use the coefficient ring $\mathcal D$ of Section~\ref{sec:digit} obtained by inverting all polynomials that are units at $0,\rho$ modulo $p$ and completing. Define a substitution on $\mathcal D$, semilinear on coefficients by $\sigma$, by
\[
 \phi(r)=r^p\left[d_1^{p-1}+
 \left(\frac{\sigma\rho}{\rho^p}-d_1^{p-1}\right)\frac r\rho\right].
\]
It reduces to Frobenius and preserves invertibility of all chosen denominators. Set $f_i=z_i/64$ and $g_i=\phi(f_i)$. After dividing $f_i$ by $r^{m_i}$ the remaining factor is a unit at both points since $d_i$, $\rho$ and $z_i(\rho)$ are units. Its image under the lift stays a unit. Invertibility after reduction suffices by the geometric series. The ratio $f_i^p/g_i$ is a principal unit after cancelling $r^{pm_i}$, with constant term $d_i^{p-1}/d_1^{(p-1)m_i}=1$. Moreover $\phi(u)(\rho)=\sigma(u(\rho))$. The chain rule gives $\partial\phi(u)=(\partial\log\phi(r))\phi(\partial u)$.
Thus \eqref{eq:B} applies, and $U_{f_i}(\rho)=L_i$ since at this point $\delta^2=1$ and its reduction is $(1-w_i)^{(p-1)/2}$.

For clarity, uniqueness of a solution to $\partial Y=C_1Y-YC_2$ in power series over the fraction field with given initial value holds here whenever $C_i(0)$ are nilpotent. If the first nonzero coefficient of a difference occurs at degree $k>0$, it is an eigenvector of the difference of left and right multiplication by those nilpotents with eigenvalue $k$. These commuting operators have nilpotent difference, a contradiction.
The determinant in \eqref{eq:B} is constant by the zero traces. If $J$ represents $q$, then $B_z^tJ+JB_z=0$ by multiplication. Therefore $U_{f_i}^tJU_{f_i}$ satisfies the same differential equation as the constant $p^2J$, with derivatives given by
$-\ell_{g_i}(B_{64g_i}^tY+Y B_{64g_i})$. Their initial values agree, proving both invariant identities.

Let $M(r)$ be the displayed matrix defining $D$ before evaluation. To check its differential equation put $a_i=a_{z_i}$, $b_i=b_{z_i}$. Under
$\partial(v_0,v_1,v_2)^t=\ell_1 B_{z_1}(v_0,v_1,v_2)^t$ the substitutions
\[
 y_0=v_0/K,\quad y_1=h y_0+v_1,\quad y_2=h^2 y_0+2hv_1+Kv_2
\]
give $\partial y_0=\ell_2(-a_2 y_0+2y_1)$ from the definition of $h$.
Next
\[
 \partial y_1=(\partial h-\ell_2 a_2h+2\ell_2h^2+\ell_1 K b_1)y_0
   +2\ell_2h v_1+\ell_1v_2=\ell_2(b_2y_0+y_2)
\]
by \eqref{eq:ricc}. The third equation follows by differentiating the polynomial identity $y_0y_2-y_1^2=v_0v_2-v_1^2$ and cancelling $y_0$ in the polynomial ring. Hence
$\partial M=\ell_2 B_{z_2} M-\ell_1 M B_{z_1}$.
By \eqref{eq:B} and the chain rule, $M U_{f_1}$ and $U_{f_2}\phi(M)$ both satisfy the equation with left coefficient $\ell_2 B_{z_2}$ and right coefficient $\ell_{g_1} B_{64g_1}$. Their constants agree, since $h(0)=0$ and $M(0)=\diag(m_2,1,1/m_2)$. Uniqueness, injection by expansion, and evaluation at $\rho$ give the first identity.
\end{proof}

\subsection{Three explicit transformations}
Use the rational functions
\[
 f=\frac{16r(r-1)^2}{(r+1)^4},\quad
 g=-4r^2(r-1)(r+1),\quad
 \widetilde g=\frac{-4r^2}{(r-1)^2(r+1)^2},
\]
\[
 u=\frac{-4r(r-1)^3(r+1)(r+2)^3}{(2r+1)^6},\qquad
 w=\frac{-4r^3(r-1)(r+1)^3(r+2)}{(2r+1)^2}.
\]
The first two pairs come from the classical quadratic change of variable for the Legendre parameter, and the third from the cubic transformation. We verify the needed identities directly. In the table put $s=r(r+1)$, $d=2s^2-2s-1$, $a=r^2-6r+1$, $b=2r^2-1$, $c=r^2+1$.
\[
\begin{array}{c|cc|cc}
 (z_1,z_2)&\ell_1&\ell_2&K&h\\ \hline
 (f,g)&-a/(r^2-1)&2b/(r^2-1)&-a/(2b)&-r(r-1)/(2b)\\[2pt]
 (f,\widetilde g)&-a/(r^2-1)&-2c/(r^2-1)&a/(2c)&-r/(2c)\\[2pt]
 (u,w)&2(d+12s)/D_0&6d/D_0&(d+12s)/(3d)&-s(s-2)/(3d)
\end{array}
\]
Here $D_0=(r-1)(r+1)(r+2)(2r+1)$. To detail the rational check, the identities
\[
 1-f=\frac{a^2}{(r+1)^4},\quad 1-g=b^2,\quad
 1-\widetilde g=\frac{c^2}{(r^2-1)^2},\quad
 1-u=\frac{(d+12s)^2}{(2r+1)^6},\quad 1-w=\frac{d^2}{(2r+1)^2}
\]
follow on expansion. In each row the definition of $h$ is equivalent to
$2h=a_{z_2}-Ka_{z_1}-(\partial K)/(K\ell_2)$, which yields the displayed last column after differentiating the third. For \eqref{eq:ricc} divide by $\ell_2$ and multiply by $16$. Using $b_z=a_z/8$ reduces the right side to
\[
 \frac{(1+8h)z_2}{1-z_2}-\frac{K^2z_1}{1-z_1}-16h^2.
\]
Substituting the five factorizations gives in order
\begin{equation}\label{eq:diff}
 -\frac{4r(r^2-1)(2r^2-2r+1)}{b^3},\quad
 -\frac{4r(r^2-1)^2}{c^3},\quad
 -\frac{8rD_0(2r+1)(2s^2-2s+2)}{9d^3}.
\end{equation}
These are also $16\partial h/\ell_2$, by the quotient rule and $ds/dr=2r+1$.

The first coefficients $(d_1,d_2)$ of $(z_1/64,z_2/64)$ are $(1/4,1/16)$, $(1/4,-1/16)$ and $(1/2,1/8)$, with $m_2=2,2,3$. They obey the required relation. At the three specializations we have
\[
\begin{array}{c|l|cc|cc}
 &\text{condition on }\rho&w_1&w_2&K(\rho)&h(\rho)\\ \hline
 1&\rho^2+1=0&-8&-8&-\rho&-(\rho+1)/6\\
 2&\rho^2+6\rho+1=0&-8&-1/8&1&1/12\\
 3&2\xi^2+1=0,\ \xi=\rho(\rho+1)&-1&-1&-(4\xi+1)/3&-(\xi+1)/6
\end{array}
\]
For the last row, $\xi$ is a unit and the norm of $1+4\xi$ is $9$, so both successive quadratic equations have unit discriminant at every $p\ge5$. The first two discriminants are $-4,32$. The roots therefore belong to an unramified extension. All roots are units. In the first two rows $\rho\pm1$ are units by evaluating their defining polynomials at $\mp1$, and the displayed factorizations then give units in the two logarithmic derivatives. In the last row $\rho,\rho+1$ are units since $\xi$ is, and $(\rho-1)(\rho+2)=\xi-2$ has norm $9/2$ in the quadratic field of $\xi$. Also $(2\rho+1)^2=1+4\xi$. These observations justify all divisions at the specializations, including when $p=5,7$.

\begin{proposition}\label{prop:neg}
For $M=-8,-64,-512$ the quotient $\cF_M^{(3)}(n)$ is integral and independent of $n$ modulo $p$.
\end{proposition}
\begin{proof}
For the first and third specializations let $L=L_1=L_2$, $\kappa=K(\rho)$ and $\beta=h(\rho)/(\kappa-1)$. The values of $\beta$ are $1/6$ and $1/8$, respectively. Define
\[
 V(t)=\begin{pmatrix}1&0&0\\t&1&0\\ t^2&2t&1\end{pmatrix},\qquad
 J=V(\beta)L V(\beta)^{-1}.
\]
Multiplication gives $V(\beta)D V(\beta)^{-1}=\diag(\kappa^{-1},1,\kappa)$. For the first row $\kappa=-\rho$ belongs to $\mathbb Q(\sqrt{-1})$. For the third row $\kappa=-(4\xi+1)/3$ belongs to $\mathbb Q(\sqrt{-2})$. Both have norm one and are nonreal. Thus $\sigma\kappa=\kappa^\tau$ with $\tau=\leg{-1},\leg{-2}$, respectively. This follows by applying Frobenius to the square root of the defining unit and reducing modulo $p$.
By Lemma~\ref{lem:matrix},
\[
 \diag(\kappa^{-1},1,\kappa)J
 =J\diag(\kappa^{-\tau},1,\kappa^\tau).
\]
The three eigenvalues are distinct in characteristic zero. Hence $J$ is diagonal for $\tau=1$ and supported on the opposite diagonal for $\tau=-1$. Since $V(\beta)$ preserves $q$ and has determinant one, the product of the outer entries is $p^2$ and the determinant is $p^3$. The middle entry is therefore $\tau p$. This gives
$(\beta,1,0)L=\tau p(\beta,1,0)$.
Because $(\beta,1,0)E_{w_1}=(\beta,1/2,0)$, the eigenvalue for the digit matrix is $\tau p\leg{1-w_1}$. At $w_1=-8$ this is $\eps p$, and at $w_1=-1$ it is $\leg{-2}\nu p=\eps p$. Multiplying the weight by $2b$ gives exactly the rows at $-8$ and $-64$.

For the second specialization $D=V(1/12)$ is rational. Thus $L_2=D L_1 D^{-1}$ and
\[
 (1/12,1,0)D=(1/6,1,0),\qquad
 (1/12,1,0)L_2=\eps p(1/12,1,0).
\]
Here $1-w_2=9/8$ gives sign $\nu$ in passing back to $F$. The row at $-512$ has $A/b=1/6$ and $\chi=\eps\nu$, as required. Lemma~\ref{lem:digit} proves the proposition for all three bases.
\end{proof}

\section{Positive bases by a truncated convolution}\label{sec:pos}
We develop a single polynomial argument for the two shifts and the shortened cutoff in \cite[Sections 2--6]{ae}. The coefficient of highest possible degree after reduction will identify the same residue for different cutoffs.

\subsection{Convolution identities}
Let $B_L(X)=\sum_{j=0}^{L-1}\binom Xj^2$, where $\binom Xj=(X)_j/j!$ and $B_0(X)=0$. This notation with an argument distinguishes the polynomial from the Bernoulli numbers. As in Lemmas 2.1--2.2 of \cite{ae}, one has
\begin{equation}\label{eq:S}
 S_{256}(n)=8n b_n^* B_n(n-1/2),\qquad
 S_{4096}(n)=32n b_n^* B_{2n}(n-1/2).
\end{equation}
For verification put $a_j=\binom{z-1}j$, $a_{-1}=0$. The relation $ja_j=(z-j)a_{j-1}$ gives
\[
 z(a_j+a_{j-1})^2=(z+2j)a_j^2+(3z-2j)a_{j-1}^2.
\]
Summing over $0\le j<m$ gives
\[
 zB_m(z)=(4z-2)B_{m-1}(z-1)+(z+2m-2)a_{m-1}^2.
\]
For $z=k+1/2$ the products of consecutive half-integers give
\[
 a_k=4^k b_k^*,\qquad a_{2k}=(-1)^k b_k^*,\qquad
 \binom z{2k+1}=(-1)^k b_k^*/2.
\]
Indeed $\prod_{i=1}^k(i-1/2)=(2k)!/(4^kk!)$, the next $k$ descending factors in $a_{2k}$ have opposite signs, and the last relation uses $z/(2k+1)=1/2$.
Take $m=k+1$ and multiply by $2b_k^*$. Since $8(k+1)b_{k+1}^*=(2k+1)b_k^*$, the difference of successive right sides of the first formula in \eqref{eq:S} is $(6k+1)16^k(b_k^*)^3$. For the second take $m=2k+1$, add $z\binom z{2k+1}^2$ to both sides, and multiply by $8b_k^*$. The resulting difference is $8(5k+1/2+z/4)(b_k^*)^3=(42k+5)(b_k^*)^3$. Both initial values vanish. At $t=2j+1$, $x=t/2$, this gives
\begin{equation}\label{eq:T}
 T_{256}(t)=t b_j^* B_{j+1}(x),\qquad
 T_{4096}(t)=t b_j^*\big(4B_t(x)+(b_j^*)^2\big).
\end{equation}

\subsection{One division for both shifts}
Set $h_0=(p-1)/2$ and define for $0\le a\le h_0$
\[
 R_a(X)=R(X)\prod_{i=1}^a\frac{4(pX+i)-2}{pX+i}.
\]
At nonnegative integers $j$ this is $C_{pj+a}/C_j$ by the binomial recurrence. The following division is a variant of the double-root argument in \cite[Section 5]{ae}.
\begin{lemma}\label{lem:poly}
Let $L\ge1$, $0\le a\le h_0$, $a<c\le p$, $m=p(L-1)+c$. Then
\begin{equation}\label{eq:Q}
 B_m(pX+a)-R_a(X)B_L(X)=L^2\binom XL^2 Q_{L,a,c}(X).
\end{equation}
The quotient belongs to $\Zp\ang{X}$, and its reduction modulo $p^k$ has degree at most $k-3$ for $3\le k\le e$.
\end{lemma}
\begin{proof}
Multiply the left side by $(L-1)!^2$. For $0\le j<L$, $0\le i<p$, cancelling the multiples of $p$ first gives
\[
 \binom{pX+a}{pj+i}=\binom Xj\, D_{j,a}(pX)G_{j,i,a}(pX),
\]
where
\[
 D_{j,a}(Y)=\prod_{\substack{1\le m<pj\\p\nmid m}}(1-Y/m)
  \prod_{\ell=1}^a\frac{Y+\ell}{Y-pj+\ell},
 \qquad
 G_{j,i,a}(Y)=\prod_{\ell=1}^i\frac{Y+a-pj-\ell+1}{pj+\ell}.
\]
The first product is the unit part at $a=i=0$ with $(p-1)j$ minus signs. The second shifts the upper index by $a$ and $G$ adds $i$ to the lower index. All denominators are units at $Y=0$. Hence the Taylor coefficient of $X^s$ in the squared multiplier is divisible by $p^s$. This and \eqref{eq:R} show that the scaled difference is integral and has degree at most $2L-2+k-1$ modulo $p^k$.

At each integer $u=0,\ldots,L-1$ we have $pu+a<m$. For $0\le v<M$,
\[
 B_M(v)=C_v,\qquad B_M'(v)=2C_v(H_{2v}-H_v),
 \qquad H_j=\sum_{l=1}^j1/l .
\]
Indeed terms with $j>v$ have double zeros. For the derivative on the other terms differentiate $\sum_{j=0}^v\binom Xj\binom vj=\binom{X+v}v$ at $X=v$ and double. The latter identity follows by extracting the coefficient of degree $v$ in $(1+z)^X(1+z)^v$.
The difference in \eqref{eq:Q} vanishes at $u$. Its derivative also vanishes because
\[
 \frac{R_a'(u)}{2R_a(u)}
 =p\big(H_{2pu+2a}^*-H_{pu+a}^*\big),
\]
where $H_N^*=H_1^*(N)$. For $a=0$ this is Lemma~\ref{lem:unit}, and each extra factor contributes $p/(2pu+2i-1)-p/(2pu+2i)$ to this half logarithmic derivative. Since $2a<p$, removing the multiples of $p$ leaves precisely $H_{2u}-H_u$ in the derivative comparison.

Division by each $X-u$ preserves integral restricted coefficients, by the formula for $(X^j-u^j)/(X-u)$ and convergence. Repeating twice at each root is valid in characteristic zero, since all other linear factors are nonzero there. This divides the scaled difference by $\prod_{u=0}^{L-1}(X-u)^2$, producing \eqref{eq:Q}. The divisor is monic of degree $2L$, so comparing degrees modulo $p^k$ proves the bound even over this nonfield.
\end{proof}

\begin{lemma}[Two top coefficients and a midpoint]\label{lem:coef}
There are constants $d_2\in p^2\Zp$, $d_3\in p^3\Zp$ depending only on $p$ such that
\begin{align}
 Q_{L,h_0,p}(X)&\equiv d_2\pmod{p^3},\label{eq:top2}\\
 Q_{(t+1)/2,0,h_0+1}(t/2)&\equiv -t d_3/2\pmod{p^4t}
 \qquad(t\ \text{positive odd}). \label{eq:top3}
\end{align}
For $p\ge7$, one also has
\begin{equation}\label{eq:mid}
 Q_{L,0,p}(L/2)\equiv0\pmod{p^5L^3}.
\end{equation}
\end{lemma}
\begin{proof}
In the scaled difference of Lemma~\ref{lem:poly}, compare the coefficient of $X^{2L-2+s}$ modulo $p^{s+1}$, first with $s=2,a=h_0,c=p$, then with $s=3,a=0,c=h_0+1$. The monic divisor gives precisely $[X^{s-2}]Q_{L,a,c}$ by the degree bound. The terms with $j<L-1$ cannot contribute since their degree before multiplication is at most $2L-4$ and the multipliers have degree at most $s$ at this precision. The sole remaining polynomial factor $\big((L-1)!\binom X{L-1}\big)^2$ is monic. Thus the required coefficient is congruent to
\[
 p^s[Y^s]\left(D_{L-1,a}(Y)^2\sum_{i=0}^{c-1}G_{L-1,i,a}(Y)^2\right)-[X^s]R_a(X).
\]
Here the last term is divisible by $p^s$ by \eqref{eq:R} and the factors defining $R_a$. Modulo $p$ the first product in $D_{j,a}$ is $(1-Y^{p-1})^j$ and the second is one. Moreover $G_{j,i,a}\equiv\binom{Y+a}i$ as Taylor series modulo $p$. Since $s<p-1$, one may take
\[
 d_s=p^s[Y^s]\sum_{i=0}^{c-1}\binom{Y+a}i^2-[X^s]R_a(X)
\]
for the indicated choices. This proves \eqref{eq:top2}; it also gives the linear coefficient modulo $p^4$ for \eqref{eq:top3}.
In the latter case $m=(pt+1)/2$. At $X=t$, symmetry of the binomial coefficients gives $B_m(pt)=C_{pt}/2$ and $B_L(t)=C_t/2$. Hence $Q(t)=0$ exactly, since $\binom tL\ne0$. Writing $Q=q_0+q_1X+p^4X^2Y(X)$ and subtracting $Q(t)$ from $Q(t/2)$ gives
$-q_1t/2+O(p^4t^2)$, as required. Here and below $O(x)$ in a valuation estimate denotes an element of $x\Zp$.

For the midpoint put $Q=Q_{L,0,p}$. Comparing the coefficient of $X^2$ in \eqref{eq:Q} gives
\[
 Q(0)=p^2H_2^*(pL)=-U''(L)
\]
because $[X]\binom Xj=(-1)^{j-1}/j$ for $j>0$, $R=1+O(X^3)$ as a formal series, and $[X^2]L^2\binom XL^2=1$.
Subtract the formula for $L$ from the one for $L+1$ and cancel $\binom XL^2$ to obtain
\[
 (X-L)^2 Q_{L+1,0,p}
 =L^2Q+D_{L,0}(pX)^2\sum_{i=0}^{p-1}G_{L,i,0}(pX)^2-R(X).
\]
At $X=L$ the $i>0$ summands have double zeros, and $D_{L,0}(pL)=1$ by reversing the units below $pL$. Its derivative with respect to $X$ is $pH_1^*(pL)$ there. Thus
\[
 L^2Q(L)=R(L)-1,\qquad
 L^2 Q'(L)=R'(L)-2(U'(L)-U'(0)).
\]
Equations \eqref{eq:R}--\eqref{eq:U} give $(Q(0),Q(L),LQ'(L))\equiv\gamma L(-1,1,2)\bmod p^5L^3$.
For a polynomial of degree at most two,
$4Q(L/2)=Q(0)+3Q(L)-LQ'(L)$. In higher degrees $k\ge3$, the error per monomial is $(2^{2-k}-3+k)L^k$, and its coefficient lies in $p^5\Zp$ by Lemma~\ref{lem:poly}. The combination $-1+3-2=0$ proves \eqref{eq:mid}.
\end{proof}

\begin{proposition}\label{prop:pos}
For $M=256,4096$ the quantities $(8/M)\cF_M^{(3)}(n)$ have the same integral residue modulo $p$ for every $n$. The quotient $\cH_{256}^{(4)}(t)$ has constant integral residue modulo $p$ for every odd $t$. For $p\ge7$,
\[
 \cH_{4096}^{(4)}(t)\equiv-3\eps H/(4p^2)\pmod{p^2}.
\]
\end{proposition}
\begin{proof}
Set $y=n-1/2$. First,
\begin{equation}\label{eq:rh}
 R_{h_0}(y)=\eps b_n^*/b_{pn}^* .
\end{equation}
For an explicit verification take $K=p(2n-1)$ in the proof of Lemma~\ref{lem:unit}. The extra product over $1\le i\le h_0$ has factors $4(K+2i-1)/(K+2i)$. Its numerators and denominators after removing the fours run through respectively the even and odd numbers strictly between $K$ and $2pn$, all units. Thus
\[
 R_{h_0}(y)=\eps\,2^{2(p-1)n}\frac{\Pi(2pn)}{\Pi_o(2pn)^2}.
\]
Since $\Pi(2pn)=2^{(p-1)n}\Pi(pn)\Pi_o(2pn)$ and $C_{pn}/C_n=\Pi(2pn)/\Pi(pn)^2$, this proves \eqref{eq:rh}.

By \eqref{eq:S}, \eqref{eq:rh}, \eqref{eq:Q} and $py+h_0=pn-1/2$ the two full differences equal
\[
 \begin{aligned}
 S_{256}(pn)-p\eps S_{256}(n)
 &=8pn^3 b_{pn}^*16^n(b_n^*)^2 Q_{n,h_0,p}(y),\\
 S_{4096}(pn)-p\eps S_{4096}(n)
 &=128pn^3 b_{pn}^*(b_n^*)^2 Q_{2n,h_0,p}(y),
 \end{aligned}
\]
using $\binom yn=4^n b_n^*$ and $\binom y{2n}=(-1)^n b_n^*$. After division, both scaled quotients equal $(b_{pn}^*/b_n^*)Q_{L,h_0,p}(y)/(4p^2)$, for $L=n,2n$ respectively. Now $b_{pn}^*/b_n^*=R(n)16^{-(p-1)n}\equiv1\bmod p$. Hence \eqref{eq:top2} gives the common residue $d_2/(4p^2)$.

For $t=2j+1$ put $x=t/2$. Equations \eqref{eq:T}, \eqref{eq:half} and \eqref{eq:Q} cancel the terms in $B_{j+1}(x)$ and $B_t(x)$ exactly. The remaining coefficients use
\[
 (j+1)\binom{x}{j+1}=x\binom{x-1}j=x4^j b_j^*,\qquad
 4\binom xt^2=(b_j^*)^2 .
\]
In the first case the numerator becomes $\eps pt (b_j^*)^3x^2 16^j Q_{j+1,0,h_0+1}(x)/R(x)$. In the second the extra term in \eqref{eq:T} contributes $\eps pt(b_j^*)^3(R(x)^{-3}-1)$. Thus
\[
 \begin{aligned}
 \cH_{256}^{(4)}(t)&=\eps\,\frac{Q_{j+1,0,h_0+1}(x)}{4p^3tR(x)},\\
 \cH_{4096}^{(4)}(t)&=\eps\,\frac{R(x)^{-3}-1+t^2Q_{t,0,p}(x)/R(x)}{(pt)^3}.
 \end{aligned}
\]
The first residue is $-\eps d_3/(8p^3)$ by \eqref{eq:top3}. For the second take $p\ge7$. Equation \eqref{eq:mid} makes the contribution of $Q$ zero modulo $p^2$ even after division. By \eqref{eq:R}, $R(x)^{-3}-1=-3\gamma x^3+O(p^5x^5)$, giving $-3\eps\gamma/(8p^3)\equiv3\eps P_2/(8p)\bmod p^2$.
Finally, expanding $1/(p-i)$ through degree three and summing shows
$2H\equiv-pP_2-p^2P_3-p^3P_4\bmod p^4$.
Since $P_4\equiv0\bmod p$ and reflection gives $2P_3\equiv-3pP_4\bmod p^2$, this yields the stated residue.
\end{proof}

\section{Pairing the residues and the exponent test}\label{sec:assembly}
\begin{proof}[Proof of Theorem~\ref{th:main}]
The five applications of Theorem~\ref{th:reflection} have the following constants. The last column multiplies the full residue to give the half residue.
\[
 \begin{array}{rr|rrrr}
 M&M'&a&c&\eta&(-1)^a\eta/(2^{a-1}c)\\ \hline
 -8&-512&3&1&\nu&-\nu/4\\
 -512&-8&3&4&\nu&-\nu/16\\
 -64&-64&3&2&1&-1/8\\
 256&16&3&4&\eps&-\eps/16\\
 16&256&4&1&\eps&\eps/8
 \end{array}
\]
Indeed the weight pairs $(b-2A,2b)$ in order are $(1,6),(4,12),(2,8),(4,12),(1,6)$, and $\eps\leg{-512}=\eps\leg{-8}=\nu$.

Proposition~\ref{prop:neg} supplies the three full residues up to constants. For $-8$, reflection makes the half residue at $-512$ constant as well. By Mao \cite[Theorem 1.1]{mao} this half residue at $t=1$ is $\nu E/4$. Hence the full residue at $-8$ is $-E$. For $-512$, Mao \cite[Theorem 1.5]{mao} gives
\[
 S_{-512}(p)-p\eps\nu\equiv p^3P/16\pmod{p^4}.
\]
The hypergeometric ratios in both of Mao's results use $(7/6)^{\overline{k}}/(1/6)^{\overline{k}}=6k+1$ and $(1/2)^{\overline{k}}/k!=C_k/4^k$, with rising factorials in these two identities. Thus the base is $-512$ and the cutoffs are $(p-1)/2$ and $p-1$, respectively. Multiplication by $-512/8$ gives the full residue $-4P$, and reflection gives $\nu P/4$. For $-64$, Sun \cite[Theorem 1.1]{sun64} gives $S_{-64}(p)-p\eps\equiv p^3E\bmod p^4$. Multiplication by $-64/8$ gives $-8E$, whose reflection is $E$.

For the positive bases Proposition~\ref{prop:pos} gives a common scaled full residue. At $256$ and $n=1$ this is $(S_{256}(p)-p\eps)/p^3\equiv-E\bmod p$ by Mao and Wen \cite[Theorem 1.1]{mw}. Thus the full residues at $256,4096$ are $-32E,-512E$. The former gives $2\eps E$ at the odd cutoff at $16$. At $t=1$ Mao and Sun \cite[Theorem 1.1]{ms} give $(T_{256}(p)-p\eps)/p^4\equiv7\eps B/24\bmod p$. By constancy and reverse reflection the full residue at $16$ is $(8/\eps)(7\eps B/24)=7B/3$. Proposition~\ref{prop:pos} already gives the last half residue with its extra digit.

Finally the quotient with factor $(-64)^{t-1}$ is exactly $(-64)^{(t-1)/2}$ times the quotient just evaluated. It has residue $E$ precisely under the disjunction in the theorem. This finishes the proof of Theorem~\ref{th:main}.
\end{proof}

\subsection{An independent check of the disputed power}
The searchable author copy of \cite[p.~19]{sun} displays $(-64)^{t-1}$ in (2.20), with $t$ denoted by $n$. We confine the discrepancy to that reading. At $p=7$ and $t=3$ successive terms of $T_{-64}(21)$ are obtained from $v_0=1$ by
\[
 v_{k+1}=-\frac{(2k+1)^3}{8(k+1)^3}v_k,\qquad
 T_{-64}(21)=\sum_{k=0}^{10}(4k+1)v_k.
\]
Exact summation gives
\[
 T_{-64}(3)=3/8,\quad T_{-64}(21)=\frac{13439367283090749}{18014398509481984},
\]
\[
 \frac{T_{-64}(21)+7T_{-64}(3)}{21^3\cdot 8}
 =\frac{59015707843033}{1297036692682702848}.
\]
The last numerator and denominator reduce to $4,2$ modulo seven. Since $-64\equiv-1\bmod7$, the square gives residue $2$ and the first power gives $5=E_4$. At this prime the longer exponent works precisely for $t\equiv1\bmod4$.

\subsection{Another reciprocal pair}
For $M=4096$, $(b-2A,2b)=4(8,21)$, and reflection with $a=3$ gives the half residue $32\eps E$ at base one. In the other direction $M=1$ gives $(b-2A,2b)=(5,42)$. The half residue at $4096$ with $a=4$ therefore yields the full residue $-6H/p^2$ modulo $p^2$ at one for $p\ge7$. These are the corresponding cases of Sun's Conjecture 21(i),(ii) in \cite[Theorem F]{sp}. The argument here does not address the two-thirds cutoff of Conjecture 21(iii).

\section{Code and reproducibility}
The reproducibility archive, including the source code, test vectors and reference outputs, is deposited at Zenodo: \href{https://doi.org/10.5281/zenodo.25756211}{doi:10.5281/zenodo.25756211}.

The accompanying Python program \texttt{verify.py} checks the rational identities by symbolic differentiation and reduction modulo the three defining polynomials, then tests the displayed congruences by direct integer arithmetic. It also checks the example at seven by exact fractions. There are 2,270 quotient tests. A second program, \texttt{referee\_checks.py}, tests 781 cases, including 355 with carries and 178 with $p$ dividing the multiplier. These sets intersect in 36 cases. A separate CUDA recurrence agrees with direct CPU sums for 1,092 weighted cutoffs. Of these, 1,090 fall within the stated ranges and are checked by \texttt{congruences.py}. No finite search is used to deduce a universal assertion.

\section{Provenance statement}
The proposed arguments draw on author research materials and the cited literature. OpenAI ChatGPT and Codex were used for mathematical development, drafting, symbolic calculations and computational checks. The manuscript is a proposed joint work. Independent human verification of the complete argument has not been established.

\end{document}